\documentclass[11pt]{amsart}
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{indentfirst,mathtools,amssymb}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{Decidability of Mutation-Acyclicity}
\author{Qiyue Tang}
\date{November 7, 2026}
\begin{document}
\begin{abstract}
Mutation-acyclicity is decidable for all finite integral skew-symmetrizable exchange matrices. Mutation equivalence up to relabeling is decidable when at least one input is mutation-acyclic.
\end{abstract}
\maketitle

\section{Introduction}

An exchange matrix is an integral \(n\times n\) matrix \(B=(b_{ij})\),
with \(n\geq0\), that admits a \emph{symmetrizer}: a diagonal
matrix \(D=\operatorname{diag}(d_1,\ldots,d_n)\) with positive integer
entries such that \(d_i b_{ij}=-d_j b_{ji}\) for all \(i,j\). Such a
matrix is called skew-symmetrizable. Its directed graph has an arrow \(i\to j\) when \(b_{ij}>0\). If \(B\) itself is skew-symmetric, we take \(b_{ij}\) parallel arrows in this direction and obtain a quiver. We call \(B\) acyclic if its directed graph has no directed cycle.

For an integer \(x\), put \([x]_+=\max(x,0)\). For \(1\leq k\leq n\), mutation \(\mu_k\) at index \(k\) sends \(B\) to the matrix with entries
\[
 (\mu_k B)_{ij}=
 \begin{cases}
 -b_{ij},&i=k\text{ or } j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,&i,j\ne k .
 \end{cases}
\]
Applying \(\mu_k\) twice negates the incident entries twice and
subtracts the correction made to each other entry. To check that
\(D\) remains a symmetrizer, use \(d_i[b_{ik}]_+=d_k[-b_{ki}]_+\)
and \(d_k[b_{kj}]_+=d_j[-b_{jk}]_+\) and the identities with all
signs reversed. They show that the corrections to opposite entries
are negatives after multiplication by their row weights
\cite{FZ}. A matrix is \emph{mutation-acyclic} if a finite sequence of mutations, possibly empty, takes it to an acyclic matrix. Otherwise it is \emph{mutation-cyclic}. Two matrices are \emph{mutation equivalent up to relabeling} if a sequence of mutations and a simultaneous permutation of rows and columns takes one to the other. Relabeling commutes with mutation after relabeling its index, so a single permutation at the end suffices.

Fomin and Zelevinsky introduced matrix mutation in their definition of
cluster algebras \cite{FZ}. A coefficient-free seed of size \(n\) consists of an exchange
matrix \(B\) and an ordered transcendence basis \((x_1,\ldots,x_n)\)
of a rational function field in \(n\) indeterminates over
\(\mathbb Q\). The basis is called its cluster.
Mutation at \(k\) updates the matrix and replaces \(x_k\) by
\[
 \frac{\prod_{i=1}^{n}x_i^{[b_{ik}]_+}
       +\prod_{i=1}^{n}x_i^{[-b_{ik}]_+}}{x_k},
\]
with empty products equal to one. The variables in
all the resulting clusters generate the cluster algebra. The
finite-type classification gives acyclic seeds of Dynkin type for
the algebras with finitely many cluster variables \cite{FZ2}.
Beyond finite type, an acyclic quiver has a hereditary path algebra,
and its cluster category realizes mutations as exchanges of
indecomposable summands \cite{BMRRT,BMR,CK}. The recognition problem
asks whether an acyclic seed exists when the given seed has directed
cycles.

Assem, Blais, Br\"ustle, and Samson \cite{ABBS} decided the first
nontrivial case, that of skew-symmetric matrices on three vertices,
by reducing arrow multiplicities under mutation. For a directed
triangle with multiplicities \(x,y,z\), Beineke, Br\"ustle, and Hille
\cite[Theorem~1.2]{BBH} showed that the triangle is mutation-cyclic
precisely when \(x,y,z\geq2\) and \(x^2+y^2+z^2-xyz\leq4\).
Akagi \cite[Theorem~1.2]{Akagi} gave the corresponding
Markov-constant criterion for skew-symmetrizable matrices on three
vertices. In arbitrary size, Buan, Marsh, and Reiten
\cite[Corollary~5.3]{BMR} showed that full subquivers inherit
mutation-acyclicity. A full subquiver retains all arrows between the
selected vertices, so finding a mutation-cyclic full subquiver
gives an obstruction. Neville \cite{Neville} extended the use of
the Markov invariant to mutation-acyclic quivers of arbitrary size.

Soukup explicitly posed algorithmic recognition for arbitrary
quivers \cite[Section~2.4.5]{SoukupThesis}. For four vertices,
Armstrong-Williams, Hirst, Jackson, and Lee
\cite[Theorem~1.1 and Corollaries~5.2--5.3]{LeeEtAl} proved that a
mutation-acyclic quiver of maximum arrow multiplicity \(h\) has a
path to an acyclic quiver along which the multiplicities stay at
most \(h^4+4h^3+6h^2\). This bounds a finite search.

The two-input problem asks whether given matrices lie in the same
mutation class. Fomin, Williams, and Zelevinsky posed the unrestricted problem for quivers
and for skew-symmetrizable matrices
\cite[Problems~2.6.14 and~2.8.2]{FWZ}. For two acyclic quivers, the
description of acyclic seeds by Caldero and Keller
\cite[Corollary~4]{CK} reduces comparison to mutations at sources and
sinks. Liu and Pan \cite[Theorem~3]{LiuPan} give the matrix version
used here. Under a one-sided promise, recognition of the other input
lets this comparison apply. Armstrong-Williams, Hirst,
Jackson, and Lee combined recognition and source--sink comparison
for four vertices \cite[Corollary~5.7]{LeeEtAl}.

\begin{theorem}\label{thm:decidability}
Mutation-acyclicity is decidable for integral skew-symmetrizable
matrices of arbitrary finite size.
\end{theorem}

\begin{theorem}\label{thm:promise}
There is an algorithm that halts on every pair of integral
skew-symmetrizable matrices. It reports when both are
mutation-cyclic and otherwise decides whether they are mutation
equivalent up to relabeling.
\end{theorem}

For skew-symmetric inputs, a dimension bound gives a finite list of
algebras whose relation-extension quivers can realize the input.
A spectral test and finite-dimensional module witnesses then give a
search that terminates on mutation-cyclic inputs. A finite folding
reduction handles general skew-symmetrizable matrices.

Mutations act separately on the connected components of the
underlying undirected graph. Every mutation term across two
components vanishes, and involutivity prevents a connected component
from splitting. Thus mutation-acyclicity is equivalent to
mutation-acyclicity of every component. The empty matrix is acyclic.

\section{Recognizing mutation-acyclic quivers}
\label{sec:recognition}

\begin{proposition}\label{prop:skew-recognition}
There is an algorithm that decides whether a finite integral skew-symmetric exchange matrix is mutation-acyclic.
\end{proposition}

It suffices to treat connected quivers. Enumerating finite mutation sequences already gives a procedure that halts with a positive answer on every mutation-acyclic input. We construct a second procedure that halts with a negative answer on every other input.

Throughout this section \(K=\overline{\mathbb Q}\), the computable algebraic closure of the rational numbers. Algebras are finite-dimensional associative unital \(K\)-algebras, and modules are finite-dimensional right modules unless specified otherwise. For an algebra \(R\), write \(\operatorname{rad}R\) for its Jacobson radical, the ideal annihilating every simple right module, and \(DR=\operatorname{Hom}_K(R,K)\) for the linear dual of its regular bimodule, with \((a f b)(x)=f(bxa)\) for \(a,b,x\in R\) and \(f\in DR\). The trace \(\operatorname{tr}\) below is the sum of the diagonal entries of an endomorphism in any basis. An algebra is basic if its semisimple quotient is a product of copies of \(K\). For modules \(M,N\), the space \(\operatorname{Ext}^q_R(M,N)\) is the degree-\(q\) right derived functor of \(\operatorname{Hom}_R(M,N)\), computed from a projective resolution of \(M\). For a basic algebra with simple right modules \(S_1,\ldots,S_n\), we take the ordinary quiver to have \(\dim_K\operatorname{Ext}^1_R(S_i,S_j)\) arrows from \(i\) to \(j\). The relation extension of \(R\) is the algebra on \(R\oplus \operatorname{Ext}^2_R(DR,R)\) with multiplication, for \(r,s\in R\) and \(\xi,\eta\in\operatorname{Ext}^2_R(DR,R)\),
\[
 (r,\xi)(s,\eta)=(rs,r\eta+\xi s).
\]
The left action on \(\operatorname{Ext}^2_R(DR,R)\) is induced by left multiplication on \(R\), and the right action is induced contravariantly by the left action on \(DR\).

\subsection{A finite list of candidates}

Let \(Q\) be a connected input quiver on \(n\geq 1\) vertices and let \(h\) be its maximum arrow multiplicity, with \(h=0\) when it has no arrows. If \(Q\) is mutation-acyclic, the exchange theorem for cluster categories realizes \(Q\) as the ordinary quiver of a cluster-tilted algebra of a connected hereditary path algebra \cite{BMR,BMRRT}. The relation extension theorem of Assem, Br\"ustle and Schiffler \cite[Theorem~3.4]{ABS} then gives a basic tilted algebra \(R\) whose relation extension has quiver \(Q\). Here a tilted algebra is the endomorphism algebra of a tilting module over a finite-dimensional hereditary algebra. Its ordinary quiver is acyclic, and is a subquiver of the relation-extension quiver \cite[Theorem~2.6]{ABS}. The algebra \(R\) is connected. Indeed, a nontrivial product has
relation extension the product of the relation extensions of its
factors, since extensions between modules supported on distinct
factors vanish. The tilted algebra furnished by the theorem has global dimension at most two. It is a quotient of the path algebra of its ordinary quiver. In a topological ordering, a path of length \(\ell\) uses \(\ell+1\) increasing vertices and has at most \(h^\ell\) choices of arrows for any given vertex sequence. Consequently
\begin{equation}\label{eq:recognition-dimension}
 \dim_K R\ \leq\ \sum_{\ell=0}^{n-1}\binom{n}{\ell+1}h^\ell ,
\end{equation}
where the term for \(\ell=0\) counts the \(n\) stationary paths. Write \(HH^q(R)\) for the degree-\(q\) Hochschild cohomology with coefficients in the regular bimodule. A path algebra has a projective bimodule resolution of length one.
For clarity, let \(P\) be such an algebra, \(V\) the subalgebra
spanned by the stationary paths, and \(W\) the \(V\)-bimodule
spanned by the arrows. The resolution is
\[
 0\longrightarrow P\otimes_V W\otimes_V P
 \longrightarrow P\otimes_V P\longrightarrow P\longrightarrow0.
\]
The right map multiplies the factors; the preceding map sends
\(p\otimes w\otimes q\) to \(pw\otimes q-p\otimes wq\), for
\(p,q\in P\) and \(w\in W\). For each path, the tensors in the middle
term represent its cuts at vertices. The tensors to the left represent
cuts at arrows, and their images are differences of consecutive
vertex cuts. These differences are independent and span the kernel
of multiplication on that path. Both tensor terms are projective
bimodules, since the stationary idempotents decompose them into
sums of tensor products of principal left and right projectives.
Thus \(HH^2(P)=0\). The tilted algebra \(R\) is derived equivalent
to a hereditary path algebra, and Hochschild cohomology is preserved
under this equivalence \cite{KellerHH}.

\begin{lemma}\label{lem:recognition-rigid}
For each positive integer \(d\), one can compute a complete list, up to \(K\)-algebra isomorphism, of \(d\)-dimensional algebras \(R\) with \(HH^2(R)=0\).
\end{lemma}

\begin{proof}
Fix the first vector \(e_1\) of the standard basis of \(K^d\) as the unit. The associative laws with that unit form an affine algebraic set, defined by the equations for the structure constants of a bilinear multiplication. The group of invertible linear maps fixing \(e_1\) acts by change of basis, and its orbits are the isomorphism classes.

For each law \(R\), the normalized Hochschild cochains in degree \(q\) are the \(K\)-multilinear maps \(R^q\to R\) vanishing when an argument is the unit. Denote the cochain space by \(C^q\) and its differential by \(\delta^q:C^q\to C^{q+1}\). For a linear map \(u\) with \(u(1)=0\) and a normalized bilinear map
\(v\), the first two differentials are
\begin{align*}
 (\delta^1 u)(a,b)&=a u(b)-u(ab)+u(a)b,\\
 (\delta^2 v)(a,b,c)&=a v(b,c)-v(ab,c)+v(a,bc)-v(a,b)c
 \qquad(a,b,c\in R).
\end{align*}
Indeed, a perturbation of the product by \(\epsilon v\) over \(K[\epsilon]/(\epsilon^2)\), preserves the unit exactly when \(v\) is normalized.
Expanding the two associations of \(abc\) and equating the
coefficients of \(\epsilon\) gives the normalized cocycles \(\ker\delta^2\). Transporting the product by the basis change \(1+\epsilon u\)
gives the coboundaries \(\operatorname{im}\delta^1\), since the
inverse change is \(1-\epsilon u\) and substitution gives
\(\delta^1 u\) up to sign. In characteristic zero the stabilizer is smooth and the orbit
map has differential of rank equal to the orbit dimension. If \(HH^2(R)=0\), the orbit dimension thus equals the dimension of the linearized space. The local dimension of the algebraic set lies between the orbit dimension and the dimension of the Zariski tangent space, which is bounded above by the dimension of the linearized space. Hence the point is smooth and belongs to a unique irreducible component. The orbit is locally closed and has full dimension in that component, so it contains a neighborhood of the point. Translating this neighborhood by changes of basis shows that the orbit is open. Two different open orbits cannot meet the same irreducible component. There are only finitely many components, so there are finitely many isomorphism classes satisfying \(HH^2(R)=0\).

The condition \(HH^2(R)=0\) is the polynomial rank test
\[
 \operatorname{rank}\delta^1+\operatorname{rank}\delta^2=\dim_K C^2.
\]
Each possible rank is expressed using minors. Isomorphism to a specified algebra is a polynomial condition with existentially quantified entries of an invertible matrix fixing \(e_1\). We use quantifier elimination for algebraically closed fields in its effective form. To eliminate an existential quantifier, write the quantifier-free formula as a disjunction of conjunctions of polynomial equations and inequations. In each conjunction take the product of the inequation polynomials, with empty product one. In the quantified variable, branch on the vanishing of leading coefficients and compute the greatest common divisor of the nonzero equation polynomials by the Euclidean algorithm. If all equations vanish identically, the conjunction has a solution exactly when the product of the inequation polynomials is nonzero as a polynomial. Otherwise take the square-free part of the greatest common divisor
by dividing it by its greatest common divisor with its derivative.
There is a solution exactly when this square-free part fails to
divide the product of inequation polynomials. In particular a
constant greatest common divisor gives no solution. Branching makes these conditions polynomial conditions in the remaining variables. Negation handles universal quantifiers. Given a list of pairwise nonisomorphic representatives, effective quantifier elimination for algebraically closed fields decides whether there is a law satisfying the rank test and isomorphic to none of those representatives. If the answer is yes, enumerate tuples of algebraic numbers, testing that same condition on each tuple, until a new representative is found. If the answer is no, return the list. Finiteness of the isomorphism classes makes this process halt.
\end{proof}

Apply Lemma~\ref{lem:recognition-rigid} to every dimension in the range \eqref{eq:recognition-dimension}. Retain the basic connected algebras of global dimension at most two with \(n\) simple modules, acyclic ordinary quiver, and relation-extension quiver isomorphic to \(Q\). 

For a finite-dimensional algebra \(R\), let \(L_x\) be left multiplication by \(x\in R\) on its underlying vector space. The Jacobson radical is the kernel of the bilinear form \((x,y)\mapsto\operatorname{tr} L_{xy}\). Indeed, the radical pairs to zero because \(xy\) is nilpotent when \(x\) is in the radical. The form on the semisimple quotient is a sum of matrix trace pairings, weighted by the multiplicities of the simple left modules in a composition series of the left regular module. Each multiplicity is positive since the regular module surjects onto the semisimple quotient. The weighted trace pairings are nondegenerate in characteristic zero. This gives the radical by linear algebra. The algebra is basic exactly when its semisimple quotient is commutative. In that case the quotient is a product of as many copies of \(K\) as its dimension. The corresponding one-dimensional simple modules are obtained by solving the unital character equations, one solution for each factor. Enumerate algebraic-number tuples
satisfying these equations until the number of distinct solutions
equals the dimension of the quotient.

For right modules \(M,N\), the ordinary bar resolution of \(M\) in degree \(q\geq 0\) is \(M\otimes_K R^{\otimes_K q}\otimes_K R\), with the free right action on the last factor. The augmentation sends \(m\otimes r_1\) to \(mr_1\) for \(m\in M\) and \(r_1\in R\).
In degree \(q\geq1\) its differential sends
\(m\otimes r_1\otimes\cdots\otimes r_{q+1}\), with \(m\in M\) and
\(r_i\in R\), to
\[
 mr_1\otimes r_2\otimes\cdots\otimes r_{q+1}
 +\sum_{i=1}^q(-1)^i
 m\otimes r_1\otimes\cdots\otimes(r_i r_{i+1})
       \otimes\cdots\otimes r_{q+1}.
\]
As a complex of vector spaces it contracts by appending the unit,
with sign \((-1)^{q+1}\) in degree \(q\) and sign \(+1\) from
\(M\) to degree zero. Substitution cancels all terms except the
identity, proving exactness. Each term is free as a right module. Applying \(\operatorname{Hom}_R(-,N)\) gives a cochain complex whose cohomology in any fixed degree is computed from just the incoming and outgoing differentials in that degree. These are finite matrices with entries polynomial in the algebra and module structure constants. This computes the ordinary quiver using \(M=S_i\), \(N=S_j\), and \(q=1\). Connectivity and acyclicity are graph tests. With \(S=R/\operatorname{rad}R\) considered as a right module, the global dimension is at most two exactly when \(\operatorname{Ext}^3_R(S,S)=0\). In a minimal projective resolution, applying \(\operatorname{Hom}_R(-,S)\) makes the differentials zero, and each nonzero projective term has nonzero top. Thus the vanishing test forces the third projective term of every simple to vanish. The bound on the projective dimensions of the simples extends to all modules by composition series. For the relation extension, compute \(\operatorname{Ext}^2_R(DR,R)\)
as a kernel modulo an image in the bar cochain complex. On these
cochains the left action applies left multiplication to the output,
and the right action precomposes with left multiplication on the
\(DR\) input. These operations commute with the differential and
give the two actions on the quotient. Use them to form the
multiplication table of the relation extension. Compute its quiver by the same radical and \(\operatorname{Ext}^1\) calculations and compare to \(Q\) over all vertex bijections.

\subsection{A test on Euler forms}

For each remaining algebra \(R\), define its Euler matrix \(E_R\) by
\[
 (E_R)_{ij}=\sum_{q=0}^{2}(-1)^q\dim_K\operatorname{Ext}^q_R(S_i,S_j).
\]
It represents the Euler pairing on the Grothendieck group of finite-dimensional modules in the simple basis. Its pairing between the classes of the indecomposable projectives and the simple classes is the identity matrix, so \(E_R\) is invertible. Write \(\rho(-E_R^{-1}E_R^{\mathsf T})\) for the maximum modulus of the complex eigenvalues of the indicated Coxeter matrix. Retain \(R\) only if
\begin{equation}\label{eq:recognition-spectral}
 \rho(-E_R^{-1}E_R^{\mathsf T})>1
 \quad\text{or}\quad
 E_R+E_R^{\mathsf T}\ \text{is positive semidefinite of corank at most one}.
\end{equation}
The roots of the Coxeter characteristic polynomial are algebraic
numbers. For each root \(\lambda\), compare
\(\lambda\overline{\lambda}\) with one by exact real algebraic
arithmetic. Rational congruence diagonalization gives the signs
and number of zero entries of the symmetrized form. Derived
equivalence induces an integral change of basis preserving the
Euler pairing. Under \(E_R\mapsto T^{\mathsf T}E_RT\) for an
invertible integral change-of-basis matrix \(T\), the symmetrized
form changes by congruence and the Coxeter matrix changes by
conjugation by \(T\).

For a connected acyclic path algebra, order the vertices so that each
arrow goes from an earlier vertex to a later one. Let \(N\) be the
strictly upper triangular matrix of arrow multiplicities. The Euler
matrix is \(I-N\), where \(I\) is the identity matrix, since the path
algebra is hereditary and the first extensions of simples count
arrows. If \(2I-N-N^{\mathsf T}\) is positive semidefinite, its
corank is at most one. For more than one vertex, \(N+N^{\mathsf T}\)
is irreducible and nonnegative by connectedness. If \(2\) is an
eigenvalue, it is the largest eigenvalue and is simple by
Perron--Frobenius. The one-vertex form is positive definite.

Otherwise \(N+N^{\mathsf T}\) has an eigenvalue greater than \(2\).
For real \(t\geq1\), the spectral radius of the nonnegative matrix
\[
 \frac{tN+N^{\mathsf T}}{t+1}
\]
is continuous in \(t\). At \(t=1\) it exceeds one, and as \(t\) tends
to infinity it tends to zero, the spectral radius of the nilpotent
matrix \(N\). At some \(t>1\) the radius is one. By Perron--Frobenius,
one is then an eigenvalue. Hence \(t(I-N)+(I-N^{\mathsf T})\) is
singular, so \(t\) is an eigenvalue of
\(-(I-N)^{-1}(I-N^{\mathsf T})\). Derived invariance now gives
\eqref{eq:recognition-spectral} for every algebra derived equivalent
to a connected acyclic path algebra.

A quasitilted algebra is the endomorphism algebra of a tilting object in a hereditary Ext-finite abelian \(K\)-category. Happel's classification \cite[Theorem~3.1]{Happel2001} implies that a connected quasitilted algebra over an algebraically closed field is derived equivalent to a connected hereditary path algebra or to a canonical algebra. A canonical algebra has an integer number \(t\geq2\) of directed arms from a common source to
a common sink. Arm \(i\) has \(p_i\geq2\) edges, and the \(t-2\)
minimal relations are linear combinations of the full arm paths.
Write \(E\) for its Euler matrix. Its diagonal entries are one,
arrows contribute \(-1\) in their source--target positions, and the
relations contribute \(t-2\) in the common source--sink position.
In a minimal projective resolution of a simple, the outgoing arrows
index the projectives in degree one, and the minimal relations
starting at its vertex index those in degree two
\cite[Lemma~2.2]{ABS}.

For the Coxeter polynomial, let \(z\) be an indeterminate and
consider \(zE+E^{\mathsf T}\). The block of internal vertices of
each arm is tridiagonal with diagonal \(z+1\), upper diagonal \(-z\),
and lower diagonal \(-1\). The determinant \(D_r\) of an \(r\)-vertex
block satisfies \(D_r=(z+1)D_{r-1}-zD_{r-2}\) for \(r\geq2\), by
expansion at an end, with \(D_0=1\) and \(D_1=z+1\). Induction gives
\(D_r=1+z+\cdots+z^r\). Put \(f_i=D_{p_i-1}\). In the inverse of the
internal block of arm \(i\), the two end diagonal entries are
\(D_{p_i-2}/f_i\), and the first-to-last and last-to-first entries
are \(z^{p_i-2}/f_i\) and \(1/f_i\). The diagonal cofactors are
the smaller tridiagonal determinants, and the off-diagonal cofactors
are products of the respective adjacent entries with the cofactor
sign. These formulas also apply when the internal block has size
one.

Eliminate the internal blocks over the field of rational functions
in \(z\). Each arm subtracts \((f_i-1)/f_i\) from both endpoint
diagonal entries and subtracts \(z^{p_i}/f_i\) and \(1/f_i\) from the
upper and lower off-diagonal entries, respectively. This uses
\(zD_{p_i-2}=f_i-1\) and the two end entries of the inverse just
computed. The original off-diagonal entries are \(z(t-2)\) and
\(t-2\). Using \(z^{p_i}=(z-1)f_i+1\), the resulting endpoint block is
\[
 \begin{pmatrix}
 d & -d+1-z\\
 -d+z-1 & d
 \end{pmatrix},
 \qquad d=z+1-t+\sum_{i=1}^{t}1/f_i.
\]
Its determinant is \((z-1)^2\). Since \(E\) is unit upper triangular
in a topological ordering, the Coxeter polynomial is
\[
 \det(zE+E^{\mathsf T})=(z-1)^2\prod_{i=1}^{t}
 (1+z+\cdots+z^{p_i-1}).
\]
In particular its spectral radius is one
\cite[Proposition~2.4]{LenzingPena}. Let \(x=(x_u)_u\) be a real vector indexed by the vertices of the
canonical quiver, with entries \(a\) and \(b\) at its source and
sink. The Euler quadratic form \(x^{\mathsf T}Ex\) is
\[
 \frac12\sum_{\text{arm edges }u\to v}(x_u-x_v)^2
 -\frac{t-2}{2}(a-b)^2.
\]
Indeed, each internal vertex occurs in two edge squares, and each endpoint occurs in \(t\) edge squares. Expanding the formula gives a unit square at each vertex, the negative arrow terms, and the term \((t-2)ab\) from the \(t-2\) canonical relations between the endpoints. On arm \(i\), subtract \(a+j(b-a)/p_i\) at distance \(j\)
from the source, for \(0\leq j\leq p_i\). The squared differences then split into a positive definite form on the internal deviations with zero endpoint values and the contribution \((a-b)^2/p_i\). The mixed term vanishes because differences of deviations sum to zero along the arm. Hence the coefficient on \((a-b)^2\) in the full form is
\[
 \frac12\left(2-t+\sum_{i=1}^t\frac{1}{p_i}\right).
\]
If this coefficient is zero, the form has corank two. If it is negative, the form is indefinite. Neither case satisfies \eqref{eq:recognition-spectral}. The canonical algebras with positive coefficient are the domestic ones, which are derived equivalent to affine hereditary path algebras \cite[proof of Proposition~2.8]{LenzingPena}. It follows that every connected quasitilted algebra satisfying \eqref{eq:recognition-spectral} is derived equivalent to a hereditary path algebra.

\subsection{Finite-dimensional module witnesses}

Happel, Reiten and Smal{\o} characterize quasitilted algebras among the algebras of global dimension at most two \cite[Theorem~II.2.3]{HRS}. In this range, \(R\) is quasitilted if and only if every indecomposable module has projective dimension at most one or injective dimension at most one. Failure is therefore witnessed by an indecomposable module \(M\) such that
\begin{equation}\label{eq:recognition-witness}
 \operatorname{Ext}^2_R(M,S)\ne 0
 \qquad\text{and}\qquad
 \operatorname{Ext}^2_R(S,M)\ne 0,
.
\end{equation}
The first condition in \eqref{eq:recognition-witness} detects a nonzero second term in a minimal projective resolution, since every simple occurs in \(S\). In a minimal injective resolution, each differential vanishes on
the socle, the sum of the simple submodules of its source. Applying
\(\operatorname{Hom}_R(S,-)\) therefore makes the differentials zero.
Every nonzero finite-dimensional injective has a simple submodule,
so the second condition detects a nonzero term in degree two.

For a fixed dimension \(m\geq 1\), an \(R\)-action on \(K^m\) is specified by \(m\times m\) matrices for a basis of \(R\), subject to its multiplication and unit equations. The common centralizer consists of module endomorphisms. A
nontrivial idempotent gives a decomposition into its image and
kernel, and a direct-sum decomposition gives such an idempotent
by projection. Thus indecomposability is expressed by the absence
of these idempotents. Both conditions are first-order over \(K\). The nonvanishing tests \eqref{eq:recognition-witness} are also first-order. In degree two of each bar cochain complex, the ranks of the incoming and outgoing maps sum to less than the dimension of the middle space exactly when the cohomology is nonzero. Quantifier elimination thus decides whether a witness of dimension \(m\) exists. Testing \(m=1,2,\ldots\) gives a procedure that halts exactly when \(R\) is not quasitilted.

\begin{proof}[Proof of Proposition~\ref{prop:skew-recognition}]
Use the finite candidate list after all the preceding tests. For each candidate run the module witness search, advancing the searches in parallel. If each candidate has a witness, return a negative answer. This includes the case of an empty list.

When \(Q\) is mutation-acyclic, a tilted algebra from the relation extension theorem belongs to the candidate list. It passes \eqref{eq:recognition-spectral} by its hereditary derived type. It is quasitilted, so the negative procedure never returns an answer in this case.

Conversely, suppose a candidate is quasitilted. The spectral test forces it to be derived equivalent to a hereditary path algebra, hence to be iterated tilted. By Barot, Fern\'andez, Platzeck, Pratti and Trepode \cite[Theorem~1.1]{BFPPT}, an iterated tilted algebra of global dimension at most two has the same relation-extension quiver as the ordinary quiver of a cluster-tilted algebra. The cluster-tilting graph of the hereditary cluster category is connected \cite[Proposition~3.5]{BMRRT}, and exchange of a cluster-tilting summand mutates the ordinary quiver \cite[Theorem~1.3]{BMR}. Therefore \(Q\) is mutation-acyclic. If \(Q\) is not mutation-acyclic, every candidate has a module witness and the negative procedure eventually returns an answer. Alternate steps of the two searches until one returns an answer.
The positive search halts on mutation-acyclic inputs, and the
negative search halts on the remaining inputs.
\end{proof}
\section{Reduction to skew-symmetric matrices}
\label{sec:folding}

Let \(C=(c_{uv})\) be a skew-symmetric integer matrix and let \(g\) be a permutation of its vertices preserving \(C\). We call the action admissible if there are no arrows within a vertex orbit and all nonzero entries of each block between two orbits have the same sign. Write \(E_1,\ldots,E_n\) for the orbits. The fold is the matrix with entries
\[
 b_{ij}=\sum_{u\in E_i}c_{uv}\qquad(v\in E_j).
\]
The sum is independent of \(v\) by invariance, and
\(
 |E_j|b_{ij}=-|E_i|b_{ji}
\)
by summing over the whole block and using skew-symmetry. Thus the
fold is symmetrized by a diagonal matrix with entries proportional
to \(1/|E_i|\), scaled to positive integers. An orbit mutation mutates once at each vertex of one orbit. These mutations commute because there are no arrows within the orbit. We use Demonet's theorem, as stated in \cite[Theorem 2.23]{Dupont}, that an admissible action on an acyclic quiver remains admissible after every orbit mutation sequence. For the fold-mutation identity \cite[Theorem~2.24]{Dupont},
fix an orbit \(E_k\) to mutate and \(v\in E_j\) with \(j\ne k\).
For \(i\ne k\), sum the two product terms of the mutation formula
over \(u\in E_i\) and \(w\in E_k\). The factors at \(w\) are unchanged
by mutations at other vertices of \(E_k\), since there are no arrows
inside \(E_k\). The common signs in the blocks give
\[
 \sum_{w\in E_k}\sum_{u\in E_i}[c_{uw}]_+[c_{wv}]_+
 = [b_{ik}]_+[b_{kj}]_+.
\]
The same computation with all entries negated gives
\([-b_{ik}]_+[-b_{kj}]_+\). Entries incident with the mutated orbit
change sign. Thus the folded update is exactly matrix mutation.

Every action by a finite group of quiver automorphisms on an acyclic quiver is admissible, and its fold is acyclic. Indeed, a directed path between vertices of the same orbit can be concatenated with its successive translates under an element taking the first endpoint to the second. This would give a directed closed walk, hence a directed cycle. An arrow inside an orbit or arrows in opposite directions between two orbits would give such a path, translating one arrow to meet the other if necessary. The same translation argument lifts a directed cycle in the fold to a path between vertices of the same orbit.

\begin{lemma}\label{lem:primitive-fold}
Suppose \(C\) is connected and mutation-acyclic, and the action of \(g\) on \(C\) is admissible. If \(\gcd(|E_1|,\ldots,|E_n|)=1\), then the fold of \(C\) is mutation-acyclic.
\end{lemma}

\begin{proof}
Choose an acyclic representative \(Q\) of \(C\). A seed with exchange quiver \(C\) is a seed of the coefficient-free cluster algebra of \(Q\). Permuting its cluster variables by \(g\) induces a direct cluster automorphism \(f\), that is, one preserving exchange quivers under the induced variable bijections. This follows by equivariance of the exchange relations under simultaneous permutation of the variables and the quiver. The order \(m\) of \(f\) is the order of \(g\), since the variables of this seed form a transcendence basis.

\emph{An invariant acyclic seed.}
Over an algebraically closed field, the cluster category of a hereditary path algebra is the orbit of its bounded derived category by \(F=\tau^{-1}[1]\), with \(\tau\) the Auslander--Reiten translation and \([1]\) the derived shift. We use the correspondence between clusters and basic cluster-tilting objects, which identifies a mutation with exchange of one indecomposable summand \cite[Section~3.1]{ASS} \cite{CK,BMR}. A basic object has pairwise nonisomorphic indecomposable summands. The direct automorphism \(f\) lifts to a derived equivalence and acts on the transjective Auslander--Reiten component, the component containing the initial shifted projectives \cite[Lemma 3.1 and Corollary 3.2]{ASS}.

Consider the repetition quiver of the hereditary section formed by the initial shifted projectives. Index its vertices by \((p,i)\), with \(p\in\mathbb Z\) and \(i\) an initial vertex, so that \(\tau(p,i)=(p-1,i)\). For each arrow \(i\to j\) of this section, the repetition quiver has arrows
\[
 (p,i)\longrightarrow(p,j),\qquad
 (p,j)\longrightarrow(p+1,i)
 \qquad (p\in\mathbb Z).
\]
In particular, the orientation used here is that of the Auslander--Reiten section. An integer vector \((h_i)_i\) defines a section \(\{(h_i,i)\}_i\) whenever
\[
 0\le h_i-h_j\le 1
 \qquad\text{for every arrow \(i\to j\) of the initial section.}
 \tag{*}
\]
Each initial arrow contributes one arrow to the section, and along every arrow the quantity \(p-h_i\) at \((p,i)\) increases by \(0\) or \(1\). Thus paths between section vertices stay in the section. Such a section projects to an acyclic seed. To see this using source and sink exchanges, first subtract the minimum height from all heights, which is a common translate by a power of \(\tau\). If the resulting vector is nonzero, choose a sink in the
initial section restricted to the vertices of maximal height.
In the current section, an incident edge to a lower vertex is
oriented into the chosen vertex: by \((*)\) it had the opposite
orientation in the initial section. Edges at equal heights keep
their initial orientation. Thus the chosen vertex is a sink in
the current section. Lowering its height by one preserves \((*)\)
and reverses its incident edges. Iteration reaches the zero vector.
Read the moves in reverse. Each move raises a source by one, which
replaces its object by its \(\tau^{-1}\)-translate in the source
exchange of a hereditary slice \cite[Section~3.2]{ASS}. Starting
from the zero section, this proves that the sections project to
acyclic seeds. A common \(\tau\)-translate also preserves cluster-tilting objects and their quivers.

The inequalities \((*)\) are preserved by pointwise minimum:
write them as \(h_j\leq h_i\) and \(h_i\leq h_j+1\), and take the
minimum on both sides of each inequality. An automorphism of the repetition quiver commuting with \(\tau\) takes \((p,i)\) to \((p+c_i,\sigma(i))\) for integers \(c_i\) and a permutation \(\sigma\). The image of a section is again a section: it has one vertex
from each translation orbit and an arrow over every adjacency of
the initial quiver. By the repetition-quiver formula, such an arrow
requires the two chosen heights to satisfy \((*)\) on that
adjacency. The coordinate permutation and additions commute with
pointwise minimum. For a finite-order translation-quiver automorphism, the pointwise minimum of the finitely many images of the zero section is an invariant section.

If \(Q\) is not Dynkin, the transjective component in the cluster category is the repetition quiver itself \cite[Section 3.2]{ASS}. The induced action of \(f\) has finite order, so the invariant section just constructed gives an \(f\)-invariant acyclic seed. If \(Q\) is Dynkin, its derived Auslander--Reiten quiver is the repetition quiver, and the projection onto the cluster Auslander--Reiten quiver is a connected regular covering with deck group generated by \(F\) \cite[Propositions~1.3 and~1.6]{BMRRT}. The rank-one case is immediate. In higher rank let \(a\) be the action of the derived lift on the repetition quiver. The derived lift commutes with the shift and the Auslander--Reiten
translation, hence with \(F\). In Dynkin type every indecomposable
object of the cluster category corresponds to a cluster variable.
Thus \(f^m\) fixes every vertex of the quotient, and \(a^m\) acts
over the identity there. Its image at a chosen vertex equals that
of \(F^k\) for some integer \(k\). Unique lifting of walks from that
vertex and connectedness of the covering give \(a^m=F^k\) on all
vertices. For each original orbit \(E_i\), choose a lift \(v_i\) of a summand corresponding to a variable in \(E_i\). Since \(f^{|E_i|}\) fixes that variable, \(a^{|E_i|}v_i=F^{k_i}v_i\) for some \(k_i\in\mathbb Z\). Commutativity with \(F\) and freeness of the deck action give
\[
 k|E_i|=mk_i .
\]
An integer linear combination of the numbers \(|E_i|\) equals
one. Multiplying that combination by \(k\) and using the displayed
identities gives \(m\mid k\). Hence \(F^{-k/m}a\) is a finite-order lift of the same action, and its invariant section projects to an \(f\)-invariant acyclic seed in this case as well.

\emph{An orbit mutation path.}
Write \(S\) for the invariant acyclic seed and \(Q_S\) for its quiver. The permutation by \(f\) on \(S\) preserves \(Q_S\). Extend it to an automorphism of the path algebra by numbering the parallel arrows in each ordered pair and sending each arrow to the arrow of the same number in the image pair. The resulting cluster action agrees with \(f\) on the transcendence basis of \(S\), and therefore agrees on every cluster variable.

Work over \(\overline{\mathbb F_q}\), the algebraic closure of a
finite field \(\mathbb F_q\). The cluster labels and quivers in
this category are obtained by the same seed mutation words, so
the permutation of the cluster variables is independent of the
field of the path algebra. Compose the path algebra automorphism with the scalar Frobenius \(\lambda\mapsto\lambda^q\) and write \(H\) for the fixed algebra. Frobenius descent makes \(H\) a finite-dimensional hereditary \(\mathbb F_q\)-algebra whose scalar extension is the path algebra \(\overline{\mathbb F_q}Q_S\) \cite[Section 3.1]{Yang}. It is indecomposable because \(Q_S\) is connected. The corresponding action on cluster-tilting objects agrees on indecomposable summands with the action on variables by \(f\). Indeed, scalar Frobenius fixes the shifted projectives and hence every reachable indecomposable summand by equivariance of exchange and uniqueness of the other complement. Denote by \(M\) the basic cluster-tilting object corresponding to the original seed with quiver \(C\). Its summands are permuted by the Frobenius action.

Frobenius descent in cluster categories gives the correspondence \cite[Theorem~3.2 and Proposition~3.5]{Yang}. The sum of a Frobenius orbit of indecomposable objects descends to one indecomposable object, and the Hom and extension spaces downstairs are the Frobenius-fixed spaces of their counterparts upstairs, with scalar extension recovering the latter spaces. In particular, a Frobenius-stable basic cluster-tilting object \(U\) descends to a basic cluster-tilting object in the category of \(H\), denoted \(U^{\mathrm{desc}}\). Rigidity descends by the extension formula. For maximality, if an object downstairs has vanishing first extensions from \(U^{\mathrm{desc}}\), its scalar extension lies in the additive closure of \(U\), and the orbit correspondence puts the original object in the additive closure of \(U^{\mathrm{desc}}\). The additive closure here consists of direct summands of finite direct sums of copies.

By \cite[Proposition 3.5]{BMRRT}, the cluster-tilting graph of \(H\) is connected. Choose a path from the shifted regular object \(H[1]\) to \(M^{\mathrm{desc}}\). Lift it inductively, starting at the object for \(S\). At a stage with lifted object \(U\), the summand exchanged downstairs comes from a Frobenius orbit of summands of \(U\). The already lifted path consists of orbit mutations from \(Q_S\), so Demonet's theorem ensures admissibility at this stage. The mutations at the vertices of the orbit commute and produce a basic cluster-tilting object \(U'\). By equivariance under Frobenius, the new summands constitute one orbit. They are distinct by basicness. They also differ from every removed summand: the mutation producing any given replacement can be performed first, when all the other old summands are still present. Consequently \(U'^{\mathrm{desc}}\) has the same unchanged summands as \(U^{\mathrm{desc}}\) and one different summand. By the two-complement theorem \cite[Theorem 5.1]{BMRRT}, it is the next object of the chosen path. At its end the lifted object is isomorphic to \(M\), since scalar extension recovers the split object. We have obtained an orbit mutation path from \(Q_S\) to \(C\), with the prescribed action at its endpoint. Folding gives a mutation path from the acyclic fold of \(Q_S\) to the fold of \(C\), with the orbit labels transported along the path. Matching the
specified labels at the endpoint relabels the full path and
preserves its acyclic endpoint.
\end{proof}

\begin{proposition}\label{prop:finite-fold-reduction}
Mutation-acyclicity of a skew-symmetrizable integer matrix reduces to a computable finite disjunction of skew-symmetric mutation-acyclicity queries.
\end{proposition}

\begin{proof}
Treat a connected matrix \(B=(b_{ij})\) of size \(n\). Compute a positive integral diagonal symmetrizer \(D=\operatorname{diag}(d_1,\ldots,d_n)\), so that \(DB\) is skew-symmetric. Set the diagonal weight of one vertex to one and propagate
\(d_j/d_i=-b_{ij}/b_{ji}\) along a spanning tree of the undirected
support. The input admits a symmetrizer, so the propagated rational
weights agree with a common rescaling of that symmetrizer and
satisfy all edges. Clear denominators. Put
\[
 L=\operatorname{lcm}(d_1,\ldots,d_n),\qquad
 e_i=L/d_i,\qquad E_i=\mathbb Z/e_i\mathbb Z .
\]
Here the sets \(E_i\) are taken disjointly. We have \(\gcd(e_1,\ldots,e_n)=1\), since each prime dividing \(L\) attains its maximum exponent in some \(d_i\). Let \(g\) act by simultaneous successor on all the \(E_i\).

Enumerate all skew-symmetric matrices on \(\bigsqcup_i E_i\) invariant under \(g\), admissible for its action, and folding to \(B\). In the \((i,j)\) block every entry has absolute value at most \(|b_{ij}|\), by the common sign condition and the prescribed column sums. This gives a finite effective enumeration. Each such matrix is connected. Indeed, for a component \(X\) write \(f_i=|X\cap E_i|\). A nonzero block has nonzero constant weighted degree at both ends, so \(X\) meets every \(E_i\) by connectedness of \(B\). Counting the arrows of a nonzero block in \(X\) from its two ends gives \(f_jb_{ij}=-f_ib_{ji}\), whereas \(e_jb_{ij}=-e_ib_{ji}\). Hence the ratios \(f_i/e_i\) all coincide. Their common reduced denominator divides every \(e_i\), so the ratio is a positive integer at most one. Thus \(X\) is the entire vertex set. Lemma~\ref{lem:primitive-fold} now gives mutation-acyclicity of \(B\) whenever one of the enumerated matrices is mutation-acyclic.

Conversely, suppose \(B\) has an acyclic representative \(A=(a_{ij})\) reached by a mutation sequence. The same diagonal \(D\) symmetrizes every matrix along the sequence. Construct an acyclic lift of \(A\) on the prescribed \(E_i\) as follows. For each pair with \(a_{ij}>0\), simultaneous successor on
\(E_i\times E_j\) has orbit length \(\operatorname{lcm}(e_i,e_j)\).
During one period, a given column occurs
\(e_i/\gcd(e_i,e_j)\) times and a given row occurs
\(e_j/\gcd(e_i,e_j)\) times. The equation \(e_ja_{ij}=-e_ia_{ji}\) implies that \(e_i/\gcd(e_i,e_j)\) divides \(a_{ij}\). Give every pair in one such orbit weight \(a_{ij}\gcd(e_i,e_j)/e_i\) in the \((i,j)\) block, put zero on the other pairs, and take the negative transpose in the opposite block. Use zero blocks when \(a_{ij}=a_{ji}=0\) and within each \(E_i\). The resulting matrix folds to \(A\), and every arrow projects to an arrow of the acyclic support of \(A\), so the lift is acyclic. Lift the reverse mutation sequence \(A\to B\) by orbit mutations. By stable admissibility and the fold-mutation formula, the endpoint is among the enumerated matrices and is mutation-acyclic. For a disconnected input, enumerate all block sums obtained by
taking one lift per component. Such a block sum is mutation-acyclic
exactly when each of its summands is. The empty block sum handles
the empty input.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decidability}]
Construct the finite family in
Proposition~\ref{prop:finite-fold-reduction} and test its members
by Proposition~\ref{prop:skew-recognition}. Return yes exactly
when one member is mutation-acyclic.
\end{proof}
\section{Mutation equivalence with a mutation-acyclic input}
\label{sec:promise}

\begin{lemma}
\label{lem:acyclic-comparison}
For two acyclic exchange matrices, mutation equivalence up to relabeling is decidable.
\end{lemma}

\begin{proof}
For a matrix $A=(a_{ij})$, a source is a vertex with no incoming arrow in the directed support $i\to j$ for $a_{ij}>0$, and a sink is a vertex with no outgoing arrow. A mutation at a source or a sink reverses the arrows incident to that vertex and preserves every absolute entry. Indeed, the two-step terms in the matrix mutation formula vanish at such a vertex. A source becomes a sink and a sink becomes a source, so no directed cycle is created.

By the acyclic source--sink theorem of Liu and Pan \cite[Theorem~3]{LiuPan}, if two acyclic sign-skew-symmetric matrices are mutation equivalent up to relabeling, they can be joined by source and sink mutations up to relabeling. Here sign-skew-symmetric means that for every pair of distinct indices the two opposite entries are both zero or have opposite signs, as they do for every skew-symmetrizable exchange matrix. In the skew-symmetric case the theorem is due to Caldero and Keller \cite[Corollary~4]{CK}. The converse holds because source and sink mutations are mutations.

Matrices of different sizes are inequivalent. For equal sizes, search all matrices reachable from the first by source and sink mutations. If $m$ is the number of unordered pairs carrying nonzero entries in the first matrix, there are at most $2^m$ states, because the absolute entries are fixed and each such pair has two possible orientations. Compare every visited matrix with every simultaneous row and column relabeling of the second matrix. The search finds a match exactly when the matrices are mutation equivalent up to relabeling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:promise}]
Apply Theorem~\ref{thm:decidability} to both matrices. If neither is mutation-acyclic, report that both are mutation-cyclic. If exactly one is mutation-acyclic, return inequivalence, since the existence of an acyclic representative is invariant under mutation and relabeling.

Suppose both are mutation-acyclic. For each matrix, enumerate all mutation words in order of length, including the empty word, and stop when the directed support of the resulting matrix is acyclic. Both searches terminate because both inputs are mutation-acyclic. By reversibility of mutation and equivariance under relabeling, the input matrices are mutation equivalent up to relabeling exactly when the two acyclic representatives are. Apply Lemma~\ref{lem:acyclic-comparison} to them.
\end{proof}

\bigskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}